\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Baris Ari},pdftitle={The exact Waring order for repeated digit blocks}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{^{\top}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The exact Waring order for repeated digit blocks\par}
\vspace{9pt}
{\large Baris Ari\par}
{\small Independent Researcher \(\cdot\) BarisLabs\par}
{\small \href{https://orcid.org/0009-0000-3220-6554}{ORCID 0009-0000-3220-6554}\par}
\end{center}
\begin{abstract}
For integers \(b,k\ge2\), consider the positive integers whose base-\(b\)
expansions consist of \(k\) copies of one block. We prove that the least
number of summands needed to represent every sufficiently large multiple
of their common gcd is \(b^{k-1}+k\). In particular, seven binary cubes
suffice and six fail infinitely often. The upper bound uses two long
blocks to control the rounding errors in a Vandermonde system. Counting
near the first occurrence of a new block length gives the matching lower bound.
\end{abstract}

\section{The order and its lower bound}
Fix \(b,k\ge2\) and put
\[
 d=k-1,\qquad P(x)=\sum_{j=0}^d x^j,\qquad
 g=\gcd(k,P(b)),\qquad h=b^{k-1},\qquad R=b^k.
\]
Repeating a block of length \(m\ge1\) and value \(a\) gives \(aP(T)\),
where \(T=b^m\) and \(T/b\le a<T\). We call such an integer a
\emph{repetition}. For instance, \(42=(101010)_2\) is a binary cube.
Summands may coincide. Let \(W_b(k)\) be the least \(w\) for which every
sufficiently large multiple of \(g\) is a sum of at most \(w\) repetitions.

Kane, Sanna and Shallit \cite{KSS} identified \(g\) as the gcd of the
repetitions, proved \(W_2(k)\le 2^{O(k^3)}\) and discussed the extension to
other bases. They asked for an improved bound. Madhusudan, Nowotka,
Rajasekaran and Shallit \cite{MNRS} had proved \(W_2(2)=4\).

\begin{theorem}\label{main}
For every pair of integers \(b,k\ge2\), we have \(W_b(k)=b^{k-1}+k\).
\end{theorem}

\begin{proof}[Proof of the lower bound]
Take any \(T=b^m\ge4\) and put \(I=[(h-1/2)T^k,hT^k)\).
No block longer than \(m\)
can occur, since the smallest contribution at length \(m+1\) is
\(TP(bT)>hT^k\). With at most \(h+k-1\) terms, at least \(h\) must
have length \(m\). Otherwise the sum is strictly below
\((h-1+k/R)T^k\le(h-1/2)T^k\), since a shorter block contributes
less than \(T^k/R\) and a length-\(m\) block less than \(T^k\).

Reduce modulo \(P(T)\). All length-\(m\) terms disappear. At most
\(k-1\) shorter blocks remain. Pad their list with zeros. Each slot
has \(T/b\) choices, since each positive integer below \(T/b\) determines
one shorter block. Thus the sums in \(I\) occupy at most
\(C=(T/b)^{k-1}\) residue classes.

Now consider the \(C+1\) multiples of \(g\)
\[
 N_j=h(T^k-1)-jg,\qquad 0\le j\le C.
\]
Indeed \(g\mid b^k-1\), so \(g\mid T^k-1\). Since \(g\le k\le h\),
we have \(gC\le hC=T^{k-1}<P(T)\), giving distinct residues.
Also \(h+gC\le2T^{k-1}\le T^k/2\), so all the \(N_j\) lie in \(I\).
At least one is missed for each such \(m\).
\end{proof}

For example, for binary cubes with \(T=8\) we have
\[
 N_{13}=2031=7+2\cdot63+2\cdot438+2\cdot511.
\]
Six terms cannot suffice. The residue \(2031\bmod 73=60\) is not a sum
modulo \(P(8)=73\) of two elements of \(\{0,7,42,63\}\).

\newpage
\section{The choice of block lengths}
We use the Vandermonde representation of \cite{KSS}. The essential
choice is to keep \(k-1\) consecutive short lengths and add two long
ones. One linear combination of the two long columns cancels the top
power and leaves successively larger entries in all other rows.
This allows a single real parameter to control \(k-1\) rounding errors.

Fix \(p=b^r\) with \(r\ge d\). Choose \(Q=b^L\), where \(L\) is large and
\(L\equiv-1\pmod{kr}\). For \(D=b^n\), \(n\ge1\), use the \(k+1\) scales
\[
 Dq_i,\qquad q=\big((b^i)_{0\le i<d},Q,pQ\big).
\]
All constants below may depend on \(b,k,p\). Dependence on \(Q\) is
indicated separately. We write
\[
 v(x)=(1,x,\ldots,x^d)\T,\qquad V=\big[v(q_i)\big]_{i=0}^{k}.
\]
Thus the row of block factors is \(v(D)\T V\). We call \(Vx\) the
moment vector of a coefficient vector \(x\).

\begin{lemma}\label{arithmetic}
The gcd of the \(P(Dq_i)\) divides \(g\). Moreover, there is a positive
integer \(\Delta\), independent of \(Q,D\), such that
\(\Delta\Z^k\subseteq V\Z^{k+1}\).
\end{lemma}
\begin{proof}
Write \(G=\gcd_i P(Dq_i)\). Each factor is \(1\) modulo \(b\), so
\(b\) is a unit modulo \(G\). From \((x-1)P(x)=x^k-1\) we get
\((Dq_i)^k\equiv1\pmod G\). Taking ratios at the nodes \(1,Q,pQ\)
gives
\[
 (b^k)^L\equiv (b^k)^r\equiv1\pmod G.
\]
Since \(\gcd(L,r)=1\), we have \(b^k\equiv1\pmod G\).
The exponents \(n,\ldots,n+d-1,n+L\) cover all residues modulo \(k\).
Those congruent to zero and one give \(G\mid P(1)=k\) and \(G\mid P(b)\).

For the second assertion, set
\(F(X)=\prod_{0\le i<d}(X-b^i)\), and let \(S\) be the Vandermonde
determinant of the short nodes. The minors using all short nodes
and either long node are \(SF(Q)\) and \(SF(pQ)\).
The roots of \(F(X)\) are at least one, whereas those of \(F(pX)\)
are less than one because \(p>b^{d-1}\). Polynomial B\'ezout over
\(\mathbb Q\), followed by clearing denominators, gives
\[
 A(X)SF(X)+B(X)SF(pX)=\Delta
\]
for \(A,B\in\Z[X]\) and a positive integer \(\Delta\).
Each minor times \(\Z^k\) lies in \(V\Z^{k+1}\) by the adjugate
identity. Evaluate at \(Q\) to conclude.
\end{proof}

\begin{lemma}\label{real}
The matrix \(V\) has a real right inverse bounded uniformly for large \(Q\).
\end{lemma}
\begin{proof}
Use the first \(k\) columns. The inverse rows are the coefficient vectors
of the Lagrange interpolation polynomials. Each short-node polynomial
acquires just the factor \((x-Q)/(b^i-Q)\) upon adjoining \(Q\).
Its coefficients remain bounded, as do those of \(F(x)/F(Q)\) at the
new node. Append a zero row to the inverse.
\end{proof}

\newpage
\section{Rounding the coefficients}
\begin{lemma}\label{round}
Given \(\epsilon>0\), take \(Q\) sufficiently large as in Section 2,
then \(D\) sufficiently large. If \(N\in g\Z\) and \(y\in\R^{k+1}\)
satisfies \(v(D)\T Vy=N\), there exists \(x\in\Z^{k+1}\) with
\[
 v(D)\T Vx=N,\qquad |x_i-y_i|<\epsilon Dq_i\quad(0\le i\le k).
\]
The choices of \(Q,D\) are uniform in \(N,y\).
\end{lemma}

\begin{proof}
By Lemma~\ref{arithmetic} and integer B\'ezout, the sum equation has
an integral solution \(x_0\) with unrestricted signs. Let \(e_j\) be
the standard coordinate vectors of \(\R^k\), numbered from zero.
The \(d\) vectors \(De_j-e_{j+1}\), \(0\le j<d\), are independent
and annihilated by \(v(D)\T\). Hence for real \(\theta_j\) we have
\begin{equation}\label{eq:target}
 V(y-x_0)=\Delta\sum_{j=0}^{d-1}\theta_j(De_j-e_{j+1}).
\end{equation}
We shall replace the \(\theta_j\) by integers, using the two long
coordinates to compensate for the change. Put
\[
 w=p^d v(Q)-v(pQ),\qquad w_j=(p^d-p^j)Q^j.
\]
Here \(w_d=0\) and \(w_j>0\) for \(j<d\).

Start with \(u=0\). For \(j=0,\ldots,d-1\) in turn, choose an integer
\(m_j\) nearest to \(\theta_j-uw_j\), then reset \(u\) to
\((\theta_j-m_j)/w_j\). This changes \(u\) by at most \(1/(2w_j)\).
Consequently the final \(u\) satisfies \(|u|\le1\) for \(Q\ge2\), and
\[
 |\theta_j-m_j-uw_j|
 \le\sum_{\ell=j+1}^{d-1}\frac{w_j}{2w_\ell}
 \le\sum_{s\ge1}Q^{-s}=\frac1{Q-1}.
\]
Indeed \((p^d-p^j)/(p^d-p^\ell)\le2\) when \(j<\ell<d\).
In particular \(|\theta_j-m_j|\le w_j+1\), uniformly in the initial
solution and the target.

Define
\[
 z=Vx_0+\Delta\sum_{j=0}^{d-1}m_j(De_j-e_{j+1}).
\]
Lemma~\ref{arithmetic} gives an integral preimage of \(z\), and
\(v(D)\T z=N\). Subtract \(\Delta Du(p^d,-1)\) from the last two
coordinates of \(y\) to form \(y'\). By \eqref{eq:target} and \(w_d=0\),
\[
 Vy'-z=\Delta D\sum_{j=0}^{d-1}(\theta_j-m_j-uw_j)e_j
       -\Delta\sum_{j=0}^{d-1}(\theta_j-m_j)e_{j+1}.
\]
The right side is \(O(D/Q)+O_Q(1)\) in maximum norm.
Lemma~\ref{real} therefore gives a real preimage of \(z\) within this
distance of \(y'\). All real preimages form a line through an integral
point with a nonzero integral direction depending only on \(V\),
obtained by clearing denominators in a rational null vector.
Rounding the parameter on that line costs \(O_Q(1)\) more.

The initial change of \(O(D)\) affected only scales at least \(DQ\).
All other scales are at least \(D\). The final error divided by each
respective scale is thus \(O(1/Q)+O_Q(1/D)\), proving the claim.
\end{proof}

\newpage
\section{Covering successive scales}
\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
Put \(p_0=b^d\), \(a=p_0^{-k}\) and \(\epsilon=a/(100R)\).
Use the two choices \(p=p_0\) and \(p=b^2p_0\).
For each choose a sufficiently large admissible \(Q\), fixed from now on.
Write \(T=DpQ\). Every sufficiently large power \(T=b^m\) occurs for
both choices, since we may take \(n=m-r-L\).

At each of the \(k\) smaller scales set the coefficient equal to three
quarters of that scale. Vary the coefficient at \(T\) over
\[
 [(1/b+2\epsilon)T,\ (h-2\epsilon)T].
\]
This produces an interval of real sums. For each multiple of \(g\) in
it, apply Lemma~\ref{round}. The smaller coefficients each give one
legal block. The largest lies in \([T/b,h(T-1)]\) once
\(\epsilon T\ge h\). It is therefore a sum of at most \(h\) legal
block values. Indeed, sums of \(j\) integers from \([T/b,T-1]\) fill
the integer interval \([jT/b,j(T-1)]\), and successive intervals have
no integer gaps because \((j+1)T/b\le j(T-1)+1\) for \(j\ge1\).
The total cost is at most \(h+k\) repetitions.

It remains to show that the intervals leave no gaps. Dividing by \(T^k\)
and using \(xP(x)\sim x^k\), their endpoints for fixed \(p,Q\) tend as
\(T\to\infty\) to those of
\[
 [1/b+2\epsilon+s,\ h-2\epsilon+s],\qquad
 s=\frac34\left(p^{-k}+\sum_{i=0}^{d-1}
                       \left(\frac{b^i}{pQ}\right)^k\right).
\]
As \(Q\) grows, the two shifts tend to \(3a/4\) and \(3a/(4R^2)\).
The resulting intervals overlap strictly since \(a\le1/4\) and \(h\ge2\).
The larger right endpoint also exceeds \(R\) times the smaller left
endpoint, since \(R/b=h\) and
\[
 \frac{3a}{4}(1-1/R)>2(R+1)\epsilon.
\]
Both inequalities are strict. We may thus fix the two \(Q\)'s large
enough for these overlaps and Lemma~\ref{round}, then take \(T\)
sufficiently large. Since \((bT)^k=RT^k\), this covers a ray.
\end{proof}

In particular \(W_2(3)=7\). The proof gives no small threshold for seven
binary cubes. Determining the exact exceptions for nine cubes
(Conjecture~16 in the preprint of \cite{KSS}) requires a separate argument.

\paragraph{Formal verification.}
The proof above does not rely on a computer calculation.
A separate \href{https://github.com/barislabs/math-research/blob/0545356616ba9d342d22ea55d9ad5499a58d7636/Proofs/ExactOrder.lean\#L1792}{Lean~4 formalisation}
of Theorem~\ref{main} proves \texttt{AllBasesWaring.exactOrder}.
The \href{https://github.com/barislabs/math-research/blob/0545356616ba9d342d22ea55d9ad5499a58d7636/VERIFICATION.md}{verification instructions}
for \href{https://github.com/barislabs/math-research/releases/tag/v1.1.0}{release v1.1.0}
specify the Lean and Mathlib versions.

\paragraph{Research roles and AI disclosure.}
Baris Ari directed the research through BarisLabs and selected this result
for publication. OpenAI Codex agents developed the mathematical argument,
wrote the manuscript and Lean proof, and checked them, including
independent AI agent review.
Original text is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
where BarisLabs controls the rights.


\begin{thebibliography}{9}\small
\bibitem{KSS}
D.~M. Kane, C.~Sanna and J.~Shallit.
Waring's theorem for binary powers.
\emph{Combinatorica} \textbf{39} (2019), 1335--1350.
\href{https://doi.org/10.1007/s00493-019-3933-3}{doi:10.1007/s00493-019-3933-3}.
Preprint \href{https://arxiv.org/abs/1801.04483v1}{arXiv:1801.04483v1}.
\bibitem{MNRS}
P.~Madhusudan, D.~Nowotka, A.~Rajasekaran and J.~Shallit.
Lagrange's theorem for binary squares.
In \emph{43rd International Symposium on Mathematical Foundations of
Computer Science}, LIPIcs \textbf{117} (2018), 18:1--18:14.
\href{https://doi.org/10.4230/LIPIcs.MFCS.2018.18}{doi:10.4230/LIPIcs.MFCS.2018.18}.
\end{thebibliography}
\end{document}